\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=30mm,vmargin=27mm,headheight=14pt]{geometry}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The primes as positive values of a polynomial of degree 36 in twelve variables},pdfauthor={D. Corradetti}}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\theoremstyle{remark}
\newtheorem{rem}[prop]{Remark}
\numberwithin{equation}{section}
\newcommand{\NN}{\mathbb N_0}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\di}{\mathrel{\mid}}
\allowdisplaybreaks[2]
\begin{document}
\title[The primes in twelve variables]{The primes as positive values of a polynomial\\ of degree 36 in twelve variables}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matematica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\date{}
\begin{abstract}
The representation of the primes by the positive values of an integral polynomial raises two quantitative questions, concerning the number of arguments and the degree of the polynomial. We construct a polynomial of total degree thirty-six in twelve nonnegative integer arguments for which the first argument determines the only possible positive value. Two related constructions give degrees sixty-nine in eleven arguments and two hundred and seventy-seven in ten. We recognize an entry of a Pell sequence by reducing a second sequence modulo a coordinate of the first. Even when a divisibility condition gives only part of the desired modulus, a bound on the reflected index recovers the full congruence. At twelve arguments we use a rational parameter whose integrality follows from the different denominators of the two coordinates of a conic. At ten arguments the leading terms of a quadratic norm cancel by means of a polynomial approximation to a cubic power of a square root. A centred product estimate and a finite group of norm-one elements complete the primality argument.
\end{abstract}
\maketitle

\section{Introduction and Motivation}\label{intro}
There are two quite different senses in which a polynomial might be said to generate primes. The first is suggested by Euler's quadratic, which takes prime values on a long initial interval. In the second one allows a polynomial to take values of either sign and asks that its positive image consist of all primes. The distinction has an elementary arithmetic origin. Once an integral polynomial takes a value $a>1$, its values on a whole congruence class of inputs are divisible by $a$. With the positive-image convention, the remaining inputs in this class may simply give negative multiples of $a$.

Putnam's observation \cite{Putnam} gives the second question a particularly simple form. If a positive integer $p$ has a given property precisely when an integral polynomial $R$ in $p$ and additional arguments can vanish, the positive values of $p(1-R^2)$ recover the integers with that property. Every additional coordinate used to shorten $R$ has a cost. Conversely, eliminating a coordinate may require a product over several choices of signs. Thus the number of variables and the total degree measure different features of a representation.

Jones, Sato, Wada and Wiens \cite{JSWW} made this distinction explicit. Their formula in twenty-six variables has degree $25$. At twelve variables they report degree $13\,697$ after equation (24) on p.~462. Matiyasevich \cite{Mat} gave a ten-variable representation, subsequently refined by Vsemirnov \cite{Vse}. The recent preprint of Z.-W.~Sun and J.~Xie, \emph{On Hilbert's tenth problem with 4 or 5 unknowns} (\href{https://hexagonmath.org/2612.00568v1}{Hexagon 2612.00568v1}, Corollary~1.2), announces a representation in five arguments. That corollary gives no numerical degree. Here we compare total degrees at fixed numbers of arguments.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}r@{\quad}l@{\quad}r@{}}
\hline
Arguments & Earlier degree and source & Present degree\\
\hline
26 & $25$ \cite[Theorem 1]{JSWW} & \textemdash\\
12 & $13\,697$ \cite[p.~462]{JSWW} & $36$\\
11 & \textemdash & $69$\\
10 & $15\,905$ \cite[p.~80, Russian original]{Mat},
 $10\,001$ \cite[Remark 3]{Vse} & $277$\\
\hline
\end{tabular}\par\smallskip
\caption{\emph{Selected degrees for positive images. The argument specifying the candidate is counted. A dash indicates an omitted comparison.}}\label{synoptic}
\end{table}

Let $\NN=\{0,1,\ldots\}$ and let $\PP$ denote the primes. In this work we give the following three explicit representations.
\begin{prop}\label{main}
For $(l,d)=(12,36),(11,69),(10,277)$ there is a polynomial $P_l\in\ZZ[x_1,\ldots,x_l]$ of total degree $d$ such that, for every $k\in\NN$,
\begin{equation}\label{fibres}
 P_l(\{k\}\times\NN^{l-1})\cap\ZZ_{>0}=
 \begin{cases}\{k+2\}&\text{if } k+2\in\PP,\\
 \varnothing&\text{otherwise.}\end{cases}
\end{equation}
\end{prop}
The degrees are those of the displayed constructions. We make no minimality claim. In particular, Table~\ref{synoptic} is a comparison of selected explicit bounds. The original degree $15\,905$ was reduced to $13\,985$ in the English translation, as reported in \cite[Remark 3]{Vse}. The eight-variable result in the title of \cite{Vse} concerns an infinite subset of primes.

\subsection{The cost of recognizing an index}
The factorial construction of Matiyasevich and the reduction of relations by Matiyasevich and Robinson \cite{Mat,MR} are central to our approach. Precise forms of the earlier tests and their formalizations can be found in P\k{a}k \cite{PakI,PakII} and P\k{a}k and Kaliszyk \cite[Secs.~5--6]{PK}. Coprime square factors, parity separation of radicals and the use of one variable for a divisibility and an inequality all occur in this literature. Vsemirnov \cite[Lemma 8 and Remarks 1--3]{Vse} also changes the auxiliary base according to the sign of a Pell congruence.

In the notation of \cite[Lemma 8]{Vse}, the product $DFI$ includes the factor $D=1+(A^2-1)C^2$ certifying that $C$ lies on the first Pell conic. Our starting point is that one may infer membership in the original Pell sequence \emph{during} the reduction of the index. This makes it possible to put an additional square test inside the second Pell equation. In twelve arguments we double a power to obtain two coprimality relations. With fewer arguments we use the undoubled power and retain a denominator until after the index has been recovered. Thus both the choice of the modulus and the order in which divisibilities are proved affect the degree. We reserve the letter $D$ in our own formulas for a translation.

A second difficulty is analytical. Three bases must have a common residue to make the two smaller indices inexpensive to specify. Moving them by one changes the factorial approximation by a term of order $kU$, where $U$ is the base of a binomial expansion. Subtracting the correct multiple of $U$ is essential. Finally, at eleven and twelve arguments the index of the largest term can itself supply a divisor of a composite candidate.

In Sec.~\ref{formula} we give the polynomials and compute their degrees. Section~\ref{pellsec} proves the index criterion. In Sec.~\ref{read} we extract the three indices from a positive value. Section~\ref{factorial} recovers a power and a factorial. In Sec.~\ref{endproof} we complete both implications of Proposition~\ref{main}. Section~\ref{checks} describes examples and exact checks.

\section{The three polynomials}\label{formula}
There is a convenient reason to take $p=k+2$. For primes, Wilson's congruence gives $k!\equiv1\pmod p$. We shall seek an even factorial $f$, treating the four smallest primes separately within the polynomial. A large even number $B$ will serve as a Pell index. For a first reading, the arithmetic purpose of the construction is to obtain
\begin{equation}\label{aim}
 f=k!,\qquad u=\left(W-\frac{k-1}{2}\right)^k,\qquad W=B-1 .
\end{equation}
Neither a factorial nor a variable exponent occurs in the polynomial.

\subsection{Common coordinates}
Use the following ordered list, stopping after the first $l$ coordinates. Every entry ranges independently over $\NN$.
\begin{equation}\label{inputs}
 (k,f_0,u_0,b_0,S_0,T_0,C_0,i_0,j,y,F_0,h_0).
\end{equation}
Put $K=10^4$, $L=10^8$, $p=k+2$, $C=C_0+1$ and $\tau=2f_0+1$. At ten arguments Wilson's residue is built directly into $f$. In the other versions the same residue will be tested by a divisibility.
\begin{equation}\label{base}
\begin{aligned}
 (f,B)&=\begin{cases}
 (1+p\tau,K(\tau+k))& l=10,\\
 (2(k+1+f_0),2K(k+1+f_0))&l=11,12,
 \end{cases}\\
 W&=B-1,\qquad w=2W-k+1,\qquad u=u_0+(K+1)W,\qquad U=Lu .
\end{aligned}
\end{equation}
Write $\delta=1$ for $l=10$ and $\delta=0$ otherwise. We introduce the two smaller Pell coordinates and their index test together.
\begin{equation}\label{ST}
\begin{aligned}
 S&=k+1+2S_0+5(f_0+\delta u_0)+p-7+2b_0,\\
 (T,Z)&=\begin{cases}
 (B-k+T_0+b_0,\ S-k-1+4B(T-B+k)) & l=12,\\
 (2T_0+2b_0+1,\ (S-k-1)^2+k(T-B+k)^2) & l=10,11 .
 \end{cases}
\end{aligned}
\end{equation}
In each pair $T$ is evaluated first. The last two formulas use an odd $T$ to control the parity of the index. Put $D=U^2$ for twelve arguments and $D=0$ otherwise. The following notation allows rational expressions at an intermediate stage only.
\begin{equation}\label{bases}
\begin{aligned}
 \nu&=\begin{cases}U+1&l=12,\\1&l=10,11,\end{cases}
 & M&=b_0/\nu,\quad m=M+1,\\
 n&=MU+1,& A&=M(U+1)+1,\\
 q&=1+(m^2-1)S^2,& r&=1+(n^2-1)T^2 .
\end{aligned}
\end{equation}
In particular $A=b_0+1$ for $l=12$. The key to using this linear polynomial as a base is to translate a coordinate of the conic at $n$.
\begin{equation}\label{long}
\begin{aligned}
 l=12:\quad &h=2h_0+k,\quad \chi=h+(D+k)UT+M^2+M,\\
 &R_h=b_0\nu^4(\chi^2-r),\qquad X=C-Sh,\\
 l=10,11:\quad &R_h=0,\qquad X=C-(M-k)UST .
\end{aligned}
\end{equation}
We use two forms of a rounding test. The second separates its two inequalities, which will be imposed by different variables.
\begin{equation}\label{test}
\begin{aligned}
 \Delta&=fX-uST,\qquad d=X^2-W^2 XST-4(\Delta)^2,\\
 d_+&=X-W^2ST+2\Delta,\\
 d_-&=(M-U^2)X-MW^2 ST-2M\Delta-U^4ST,\\
 d_l&=\begin{cases}d&l=12,\\ d_+&l=11,\\ 2Md-U^2X^2&l=10.\end{cases}
\end{aligned}
\end{equation}

\subsection{The arithmetic congruence}
The fraction $e/a$ below will combine the tests for the two smaller indices, a power, the largest index and, where needed, a factorial residue. Its numerator and denominator are used separately in the polynomial.
\begin{equation}\label{arith}
\begin{aligned}
 Q&=4mw-w^2-4,\qquad R=(w^2-4)Su-w^2u^2+4,\\
 (b,c)&=\begin{cases}
 (MpQ,\ pQZ+MQ(f-1)+MpR)&l=11,12,\\
 (MQ,\ QZ+MR)&l=10,
 \end{cases}\\
 J_0&=\begin{cases}j&l=12,\\j+2&l=10,11,\end{cases}
 \quad a=2Cb,\qquad e=2Cc+b(J_0-B).
\end{aligned}
\end{equation}
The actual polynomials use $\bar a=\nu^2a$, $\bar e=\nu^2e$, $\bar Q=\nu Q$ and $\bar q=\nu^2q$. For example, at twelve arguments
\begin{equation}\label{clear}
 \bar Q=4(A+U)w-(w^2+4)\nu,\qquad
 \bar q=\nu^2+\big((A+U)^2-\nu^2\big)S^2 .
\end{equation}
Similarly $\nu^2 c=p\bar Q\nu Z+b_0\bar Q(f-1)+b_0p\nu R$. These identities and \eqref{long} clear all the variable denominators.

\subsection{An auxiliary pair of conics}
We retain $F$ as a coordinate whenever possible. At eleven arguments we use the freedom to choose the multiple $E$ to impose the second inequality in \eqref{test}.
\begin{equation}\label{F}
\begin{aligned}
 l=12:\quad & F=1+F_0,\quad E=2C^2(i_0+1)\bar Q,\\
 & R_F=\nu^2(F-1)-(A^2-1)\bar q E^2,\\
 l=11:\quad & F=1+M+F_0,\quad E=4CQ\big(C(i_0+1)+(1-d_-)(F-1)\big),\\
 & R_F=F-1-(A^2-1)qrE^2,\\
 l=10:\quad & E=4C^2(i_0+1),\quad F=1+(A^2-1)qrE^2,\quad R_F=0 .
\end{aligned}
\end{equation}
With a second conic we shall recognize $C$ without testing $1+(A^2-1)C^2$ for squareness. The two versions use different powers of the same unit.
\begin{equation}\label{reflected}
\begin{aligned}
 l=12:\quad &J=2F-1,\quad G=(A+1)J^2-A,\quad H=J(j+C)-C,\\
 l=10,11:\quad &G=(A+1)F-A,\qquad H=j+2,\\
 &I=1+(G^2-1)H^2\qquad\text{in all cases}.
\end{aligned}
\end{equation}

\subsection{The last equation}
We choose an upper bound $V$ for certain signed roots and a rational shift. At ten arguments the leading part of this bound is also an approximation to one root. Write
\begin{equation}\label{V0}
\begin{aligned}
 V_0={}& S+k+1+4B(T+B+k)+f+1\\
       &{}+(w^2+4)Su+w^2u^2+4+j+2+B\\
       &{}+\begin{cases}0&l=12,\\ (S+k+1)^2+k(T+B+k)^2&l=10,11.\end{cases}
\end{aligned}
\end{equation}
For $l=10$ alone introduce the polynomials
\begin{equation}\label{approx}
\begin{aligned}
 P&=(A+1)(A^2-1)qE^2H,\qquad P_0=(M+1)(M^2-1)qE^2H,\\
 P_1&=(A^2+AM+M^2+A+M-1)qE^2H,\\
 V_1&=HnT+P\left((nT)^3-\tfrac32 nT(T^2-1)\right)
             +\tfrac38 P_1(T^3-2T).
\end{aligned}
\end{equation}
Here $P=P_0+nP_1$ because $A=n+M$, and $16\di E^2$ clears both numerical denominators. Set
\begin{equation}\label{major}
\begin{aligned}
 V&=1+\begin{cases}
 pV_0+40F^4(j+C)&l=12,\\
 pV_0+(H+C)mS+nTGH&l=11,\\
 V_0+(H+C)mS+H^2nT+V_1&l=10,
 \end{cases}\\
 \lambda&=\begin{cases}F-1&l=11,12,\\a&l=10,\end{cases}
 \qquad J_1=\begin{cases}j+1&l=12,\\H&l=10,11.\end{cases}
\end{aligned}
\end{equation}
The square tests are combined in one equation. With $\zeta=\lambda^2(H+C)^2q$ used only if $l<12$, form
\begin{equation}\label{N}
\begin{aligned}
 x&=\bar a y+\bar e-\lambda\big((2d_l-1)J_1^2-V\big),\\
 N&=\begin{cases}
 x^2-\lambda^2\bar q F I&l=12,\\
 \big(F(x^2-\lambda^2 rI)+\zeta\big)^2-4\zeta F x^2&l=10,11 .
 \end{cases}
\end{aligned}
\end{equation}
Our polynomials are
\begin{equation}\label{P}
 \boxed{\quad P_{12}=p(1-R_h^2)-R_F^2-N^2,\qquad
 P_l=p(1-R_F^2-N^2)\quad(l=10,11).\quad}
\end{equation}
Thus all final expressions are integral polynomials even before the conditions $R_h=R_F=N=0$ are imposed.

\subsection{Computing the degrees}
The independent arguments in \eqref{inputs} matter in this calculation. In particular $F$ has degree one in two of the constructions, whereas in the third it contributes its entire degree after substitution.
\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}c|rrrrrrrrrrrrr@{}}
$l$ & $X$&$d_l$&$E$&$F$&$R_F$&$G$&$H$&$\lambda$&$V$&$x$&$N$&$P_l$\\
\hline
12&2&6&6&1&18&3&2&1&5&9&18&36\\
11&4&5&10&1&34&3&1&1&7&8&34&69\\
10&4&13&3&20&0&22&1&4&26&30&138&277
\end{tabular}\par\smallskip
\caption{\emph{Degrees or upper bounds in the independent coordinates. The zero entry denotes a vanishing residual.}}\label{degrees}
\end{table}

At twelve arguments $\deg R_h\le13$ and $\deg\bar e\le8$. In \eqref{N} the radical term has degree $17$. The degree $18$ of $R_F$ follows from \eqref{clear}. At eleven arguments the top part of $d_-$ has degree $6$. Setting $M=0$ in this part leaves the nonzero top part of $-U^4ST$. Consequently $E$ has degree $10$, $R_F$ has degree $34$ and $N$ has degree at most $34$. In both cases the highest parts of the squared residuals in \eqref{P} have the same sign. This proves equality for the first two degrees in the last column.

The last row requires a cancellation. On any ray with strictly positive direction in the ten raw coordinates, write $t$ for the scale. The orders of $P,P_0,P_1$ are $17,14,15$ respectively. Since $GH=H+Pr$, the dominant root is close to $H\sqrt r+Pr^{3/2}$. Indeed
\begin{equation}
 GH\sqrt r-\sqrt{rI}=\frac{\sqrt r\,(H^2-1)}{GH+\sqrt I}.
\end{equation}
Put $b'=T^2-1$. Expanding $(1-b'/(nT)^2)^{3/2}$ at zero yields
\begin{equation}\label{cancel}
 r^{3/2}=(nT)^3-\tfrac32 nT b'+\tfrac38 (b')^2/(nT)+O(t^{-3}).
\end{equation}
The error follows from $(b')^3/(nT)^3=O(t^{-3})$. To make the third term polynomial we use
\begin{equation}
 \frac{P(b')^2}{nT}-P_1(T^3-2T)
   =\frac{P_1}T+\frac{P_0(b')^2}{nT}=O(t^{15}).
\end{equation}
It follows that $V_1-\sqrt{rI}=O(t^{15})$. Thus $x-a\sqrt{rI}=O(t^{19})$ and $x+a\sqrt{rI}=O(t^{30})$. The polynomial $x^2-a^2rI$ has degree at most $49$, since a higher homogeneous part would vanish on the open positive orthant.

Equality can be read off from the cubic term in $H$. Regard $H=j+2$ as the independent last Pell coordinate. In $x$ the degree $30$ part of $aV_1$ is linear in $H$, while the degree $19$ part of $-2ad_{10}H^2$ is quadratic in $H$ and nonzero. The remainder $x-aV_1+2ad_{10}H^2$ has degree below $19$, and $rI$ is at most quadratic in $H$. The cross term between the two indicated parts therefore gives a nonzero cubic contribution of total degree $49$. Since $\deg\zeta\le14$, the square in \eqref{N} has degree $2(20+49)=138$ and the subtraction has degree at most $94$. This proves the last assertion of Table~\ref{degrees}.

\section{Recognizing a Pell coordinate by reflection}\label{pellsec}
The standard Pell parametrization puts a sequence of integers on a conic. It leaves open which point of the sequence has been selected. In the present construction a congruence with a second conic recovers both membership and position.

For $a\ge2$ write
\begin{equation}\label{units}
 \chi_a(t)+\psi_a(t)\sqrt{a^2-1}
       =(a+\sqrt{a^2-1})^t\qquad (t\in\ZZ).
\end{equation}
Here $\psi_a(-t)=-\psi_a(t)$ by conjugation. All nonnegative solutions of $x^2-(a^2-1)y^2=1$ are obtained with $t\ge0$. Indeed, if $y>0$ then $(a-1)y<x\le ay$. Multiplication by the inverse unit replaces $y$ by $ay-x\in[0,y)$ and keeps the first coordinate positive. Descent ends at $(1,0)$.

The recurrence with initial values $0,1$ and rule $\psi_a(t+2)=2a\psi_a(t+1)-\psi_a(t)$ gives, for $t\ge0$,
\begin{equation}\label{basic}
 \psi_a(t)\equiv t\pmod{a-1},\qquad
 a^t\le\psi_a(t+1)\le(2a)^t.
\end{equation}
In fact each positive term grows by a factor at least $a$. Modulo any positive integer the consecutive pairs are periodic from the start, since the recurrence is invertible on a finite set.

\begin{lem}\label{bridge}
Let $A\ge3$, $C>1$, $t>0$, $Y=\psi_A(t)$ and $2C^2\di Y$. Put $F=\chi_A(t)^2$ and let $G,H,I$ be as in \eqref{reflected}. Write $h'=2$ for twelve arguments and $h'=1$ otherwise, and $J=\chi_A(h't)$. Suppose $I$ is a square and, for some positive divisor $J'$ of $J$,
\begin{equation}\label{lost}
 J'\di H+C,\qquad J'>2\psi_A(h't).
\end{equation}
Then $J\di H+C$, $C=\psi_A(s)$ for some $s\ge1$ and $J_0\equiv\pm s\pmod{2C}$.

Conversely, if $C=\psi_A(B)$ with $B$ positive and even, $Y$ may be taken divisible by any prescribed multiple of $2C^2$. For a suitable fixed $Y$ there are arbitrarily large $j$ giving $I$ square, $J\di H+C$ and $J_0\equiv B\pmod{2C}$.
\end{lem}
\begin{proof}
Write $H=\psi_G(r_0)$ with $r_0>0$. By doubling, $\chi_A(2t)=2F-1$. Thus in both cases $G\equiv-A\pmod J$, and $\psi_{-A}(r_0)=(-1)^{r_0-1}\psi_A(r_0)$ by the recurrence. In the quadratic ring of \eqref{units}, reduction modulo $J$ makes the power of exponent $2h't$ equal to $-1$. Indeed the first coordinate at $h't$ vanishes there and the norm is one. Reducing $r_0$ modulo $2h't$ to a signed representative of absolute value $s\le h't$ gives
\begin{equation}\label{fold}
 H\equiv\epsilon\psi_A(s)\pmod J,\qquad \epsilon\in\{1,-1\}.
\end{equation}
Now $\epsilon\psi_A(s)+C$ is divisible by $J'$ and has absolute value less than $J'$, by \eqref{lost} and $C\le Y$. Thus $\epsilon=-1$ and $\psi_A(s)=C$. Returning to \eqref{fold} recovers the full modulus. This is the point at which the separate condition on the conic at $C$ becomes unnecessary.

We next show that $C\di t$. Modulo $C$ the power with exponent $s$ is a scalar $x_0=\chi_A(s)$ with $x_0^2\equiv1$. If division of $t$ by $s$ left a nonzero remainder, the second coordinate at that remainder would be strictly between $0$ and $C$, contradicting $C\di Y$. Writing $t=sv$, multiplication of powers gives
\begin{equation}
 Y/C=\psi_{x_0}(v)\equiv v x_0^{v-1}\pmod C .
\end{equation}
The congruence follows by induction from $x_0^2\equiv1$. As $C^2\di Y$, it gives $C\di v$. In both cases $G\equiv1\pmod{2C}$ since $F=1+(A^2-1)Y^2$. At twelve arguments $J\equiv1$ as well, so $H\equiv J_0$ in all cases. Therefore $J_0\equiv r_0\equiv\pm s\pmod{2C}$.

For the converse, choose $t$ by periodicity so that $Y$ is a multiple of the prescribed integer. Fix it. Take $r_0=B+2h't\,\ell$ with $\ell$ positive and even. The power at $2h't$ is $-1$ modulo $J$, and $B$ is even. Hence $H_{r_0}=\psi_G(r_0)$ satisfies
\begin{equation}
 H_{r_0}\equiv-C\pmod J,\qquad H_{r_0}\equiv B\pmod{2C}.
\end{equation}
Here $C\di t$ follows as above. At twelve arguments set $j=(H_{r_0}+C)/J-C$, and otherwise set $j=H_{r_0}-2$. Both choices give arbitrarily large nonnegative integers with the required congruence.
\end{proof}

\begin{rem}
For $A=67$, $B=2$, $C=134$ and $t=536$, the power formula gives $2C^2\di\psi_A(t)$. With $h'=1$ the number $J$ is divisible by $31$. Indeed $67\equiv5\pmod{31}$ and successive doubling gives $\chi_5(8)\equiv0\pmod{31}$, so the odd multiple $536=67\cdot8$ has the same property. Even $J/31$ exceeds $2\psi_A(t)$. This gives an example of a proper divisor as in \eqref{lost}.
\end{rem}

\section{Reading the three indices}\label{read}
The argument has two stages. First we check that positivity forces the exact equations, including on fibres where the candidate is already prime. We then assume that a composite has been represented and recover the three indices.

\subsection{Denominators and the small primes}
For $l=10,11$ positivity gives $R_F=N=0$ at once. For $l=12$ it first gives $R_h=0$. Suppose $b_0>0$ and write $M=a_0/d_0$ in lowest terms with $d_0>0$. The fraction $M^2+M$ has denominator exactly $d_0^2$, since $a_0(a_0+d_0)$ is relatively prime to $d_0$. Consequently $\chi^2$ has denominator $d_0^4$, while the denominator of $r$ divides $d_0^2$. The equality $\chi^2=r$ forces $d_0=1$. This explains the translation in \eqref{long}.

Thus $M$ is an integer also in the twelve-variable case, including $b_0=0$. It follows that $\nu^2\di R_F$. Since $\nu>p$, positivity forces $R_F=0$. We now have $F-1=(A^2-1)qE^2$ and $\nu\di E$. Hence $\nu^2$ divides $\lambda,\bar a,\bar e$, and $\nu^4\di N$. Again positivity forces $N=0$. This proves that every positive output equals $p$.

\begin{rem}\label{small}
If $M=0$, then $F=1$, $\lambda=0$ and $Q=-(w-2)^2\ne0$. In \eqref{N} the only remaining condition is $\bar e=0$, equivalent to $Z=0$. For $l=12$ this means $T_0=0$ and
\begin{equation}\label{coin}
 2S_0+5(f_0+\delta u_0)=7-p .
\end{equation}
Indeed $4BT_0$ cannot be cancelled if $T_0>0$. For $l=10,11$ the same equation is accompanied by $k(T-B+k)^2=0$. The nonnegative combinations of $2$ and $5$ at most $5$ are $0,2,4,5$. Thus the only possible outputs on this branch are $7,5,3,2$. All four occur, as shown in Sec.~\ref{checks}.
\end{rem}

\subsection{Separating the roots}
Suppose henceforth that $M>0$ and $p$ is composite. Then $k\ge2$, $S\ge2b_0$ and $T>1$. We have $w>4$, so $Q\equiv-4\pmod w$ gives $Q\ne0$. At twelve arguments $\chi=\sqrt r\le nT$ gives $M\ge U^2+k$, since otherwise $(D+k)U>n$. In particular $Q>0$ there.

At eleven arguments $F\ge2$. The equality $R_F=0$ makes $E$ nonzero and implies $C^2\di F-1$, since $C\di E$. Returning to the formula for $E$ shows that $4C^2Q\di E$. If $d_-\le0$, it also gives $|E|\ge4(F-1)$, impossible by \eqref{F}. This use of the free multiple ensures that $d_->0$. It follows that $M>W$. Indeed, if $M\le W$, then $X\ge-MUST$ and
\begin{equation}
 \frac{d_-}{ST}\le (U^2+2fM)MU+2Mu-U^4<0
\end{equation}
because $U>10^8 W$ and $f<W$. Thus $Q>0$ at eleven arguments as well.

At twelve arguments $\bar q F I$ is a square by \eqref{N}. We have $\bar q\di F-1$ since $\nu\di E$. Also $J^2\equiv1$ modulo both $\bar q$ and $F$, so $G$ and $I$ are $1$ modulo both. Thus $\bar q,F,I$ are pairwise coprime and each is a square. Since $\bar q=\nu^2q$, so is $q$.

At ten and eleven arguments the four factors of the norm in \eqref{N} give
\begin{equation}\label{signed}
 \frac{x}{\lambda}=\pm\sqrt{rI}\ \pm(H+C)\sqrt{q/F}.
\end{equation}
Here $\lambda\ne0$ and $F>q(C+1)^2$ by \eqref{F}. Since $I>H^2$, the second term has absolute value less than $H$ and the sum cannot vanish. Isolating one root and squaring shows that both roots are rational. Thus $rI$ and $qF$ are integer squares. As $F\equiv1\pmod q$ and $G\equiv1\pmod r$, it follows that $q,r,F,I$ are individually squares. In particular $H=\psi_G(r_0)$ with $r_0\ge2$ since $H\ge2$, so $H\ge2G$.

\subsection{The strict inequalities}
In every case $\bar a/\lambda>0$. We have $|e/a|\le V_0$ by \eqref{arith}, and $|\bar a/\lambda|\le p$. For the latter bound at eleven and twelve arguments, respectively, use
\begin{equation}\label{ratioLambda}
 \frac{\lambda}{2CMQ\nu^2}=
 \begin{cases}
 2C^3(i_0+1)^2 q\,\nu(A+1)Q&l=12,\\
 8C^3 i^2 qr\,(U+1)(A+1)Q&l=11,
 \end{cases}
 \quad i=\frac{E}{4C^2Q}\quad(l=11).
\end{equation}
These are positive integers. At ten arguments $Q$ can still be negative at this stage. We have $\lambda=a\ne0$, so $\bar a/\lambda=1$ and $|Q|\ge1$ suffices for the bound using $V_0$.

Write $\Lambda=x/\lambda$. At twelve arguments $|\Lambda|=\sqrt{\bar q F I}$. We have $\sqrt F\ge A\sqrt{\bar q}$ since $|E|\ge2\nu$. Combining this with $G\le8AF^2$ and $H\le2F(j+C)$ gives $|\Lambda|\le16F^4(j+C)$. For the other versions \eqref{signed} gives $|\Lambda|\le nTGH+(H+C)mS$. At ten arguments $V_1\ge0$ by $n,T\ge2$, and $GH\le H^2$. Therefore $V>|\bar e/\lambda|+|\Lambda|$ in all cases. Now
\begin{equation}\label{ysign}
 \frac{\bar a y+\bar e}{\lambda}=(2d_l-1)J_1^2-V+\Lambda .
\end{equation}
If $d_l\le0$, the right side is below $-|\bar e/\lambda|$, impossible for $y\ge0$.

Put $z=X/(ST)$. We claim that
\begin{equation}\label{round}
 z>W^2,\qquad |f-u/z|<1/2,\qquad z<2u,\qquad M>U^2/2 .
\end{equation}
At ten and twelve arguments $d>0$ gives $z^2-W^2z-4(fz-u)^2>0$. For $z\le0$ this is impossible because $8fu>W^2$ by \eqref{base}. For $z>0$ division gives the first three inequalities. The last comes from $d_{10}>0$ or the bound on $\chi$. At eleven arguments $d_+>0$ implies $X>0$. Adding $d_+$ and $d_-/M$ gives $(2-U^2/M)z>2W^2+U^4/M$. The two separate inequalities then give $-X/2<\Delta<X/2$, as claimed.

In particular $u>(f-1/2)W^2>W^3/(4K)$, since $f\ge (W+1)/K$. Hence
\begin{equation}\label{sizes}
 U>2500W^3,\qquad M>U^2/2,\qquad 0<Q<16MW .
\end{equation}

\subsection{Recovering the full modulus}
Write $S=\psi_m(\alpha+1)$ and $T=\psi_n(\gamma+1)$ with $\alpha,\gamma\ge0$. Since $T>1$ we have $T\ge2n$. Now $C\ge zST>W^2 ST>2A$ by \eqref{long} and \eqref{sizes}. Set
\begin{equation}\label{YE}
 Y=\begin{cases}|E|\sqrt q&l=12,\\ |E|\sqrt{qr}&l=10,11.\end{cases}
 \qquad Y=\psi_A(t),\qquad \sqrt F=\chi_A(t).
\end{equation}
These identities follow from \eqref{F}. We have $2C^2\di Y$.

At twelve arguments $J=2F-1$ already divides $H+C$. Otherwise put $J=\sqrt F$. Multiplying \eqref{signed} by $\lambda$ and using $\gcd(J,q)=1$ gives $J\di\lambda(H+C)$. At eleven arguments $\lambda=F-1$ is coprime to $J$. At ten arguments $\lambda=2CMQ$ and $F\equiv1\pmod{2CM}$, so $\gcd(J,\lambda)\le Q$. Thus in both shorter versions
\begin{equation}
 J'=\frac{J}{\gcd(J,\lambda)}\di H+C,\qquad
 J'\ge J/Q>2Y
\end{equation}
since $\sqrt{A^2-1}>A-1>2Q$. At twelve take $J'=J>2\psi_A(2t)$. Lemma~\ref{bridge} applies. It gives $C=\psi_A(s)$, $s\ge3$, $J_0\equiv\pm s\pmod{2C}$ and $J\di H+C$. In particular \emph{both} terms of \eqref{signed} are integers. This last assertion is essential for the following divisibility.

By \eqref{ysign} and \eqref{ratioLambda} we now have
\begin{equation}\label{partial}
 2CMQ\di e .
\end{equation}
For $l=10$ use $\lambda=a$. Thus $2C\di b(J_0-B)$. The surviving modulus exceeds $B+s$. Indeed $C/s\ge\psi_A(3)/3>A^2$ by \eqref{basic} and $b<16M^2pW$, whence
\begin{equation}
 \frac{2C}{\gcd(2C,b)}\ge\frac{2C}{b}>
 \frac{sU^2}{8pW}>B+s .
\end{equation}
The signed congruence therefore gives $s=B$ with the positive sign, so $2C\di J_0-B$ in full.

\subsection{The smaller indices}
Removing $b(J_0-B)$ from \eqref{partial} gives $MQ\di c$, hence $M\di pQZ$. Since $Q\equiv-(w-2)^2\pmod M$,
\begin{equation}\label{survive}
 \frac{M}{\gcd(M,pQ)}\ge \frac{M}{p(w-2)^2}>20W^3
\end{equation}
by \eqref{sizes} and $p<W$. Also $2A<m^3$ and $n\ge m$. Thus $m^{\alpha+\gamma}\le ST<C\le(2A)^W<m^{3W}$. Put $a_1=\alpha-k$ and $a_2=\gamma-(W-k)$. By \eqref{basic} the left side of \eqref{survive} divides $a_1+4Ba_2$ at twelve arguments and $a_1^2+ka_2^2$ otherwise. Both have absolute value below $20W^3$ since $|a_i|<3W$. In the first case $|a_1|<4B$ and in the second $k>0$. We conclude that
\begin{equation}\label{indices}
 C=\psi_A(W+1),\qquad S=\psi_m(k+1),\qquad T=\psi_n(W-k+1).
\end{equation}
Now $M\di Z$ exactly and \eqref{arith} gives $Q\di pR$. At twelve arguments $\chi$ is odd since $n$ is odd. Hence $k$ is odd by \eqref{long}. At ten and eleven arguments $T$ is odd and $\psi_n(j)\equiv j\pmod2$, giving the same conclusion since $B$ is even. A composite $p$ must therefore be at least $9$, so $k\ge7$ is odd and $v=w/2$ is integral.

\section{A centred factorial approximation}\label{factorial}
The central term of the product $W(W-1)\cdots(W-k+1)$ is $v=W-(k-1)/2$. Pairing equidistant factors cancels the first-order error in approximating this product by $v^k$. Before using that symmetry we must identify the variable $u$. In particular, we cannot estimate the size of the modulus by assuming \eqref{aim}.

\subsection{The size of the power modulus}
For $a\ge2$ set $z_j(a)=\psi_a(j+1)/(2a)^j$. The recurrence gives $z_0=z_1=1$ and $z_j=z_{j-1}-z_{j-2}/(4a^2)$. Positivity and summation of the successive differences yield
\begin{equation}
 1-\frac{j}{4a^2}\le z_j(a)\le1 .
\end{equation}
To separate the contribution of the bases from the errors of the three recurrences, put $\mathcal Y(t)=(t+1)^W/t^{W-k}$ for real $t>0$. With $t_0=U+1/M$ the bases are $A=M(t_0+1)$, $n=Mt_0$ and $m=M+1$. Thus \eqref{indices} gives
\begin{equation}\label{ratio}
 \frac C{ST}=\mathcal Y(t_0)(1+1/M)^{-k}(1+\epsilon),\qquad
 |\epsilon|\le W/M^2 .
\end{equation}
Indeed, numerator and denominator of the ratio of normalized terms lie in $[1-W/(4M^2),1]$. On the other hand, directly from \eqref{long},
\begin{equation}\label{shifted}
 \frac C{ST}=z+(M-D-k)U+\theta,\qquad
 \theta=\begin{cases}1-n+\sqrt r/T-(M^2+M)/T & l=12,\\0&l=10,11.\end{cases}
\end{equation}
Here $0\le\theta\le1$ because $0\le n-\sqrt r/T<1/n$ and $T\ge n^2$ by \eqref{indices}, so $(M^2+M)/T\le2/U^2$.

Since $\mathcal Y(t_0)\ge U^k$ and $(1+1/M)^{-k}\ge1-k/M$, \eqref{sizes} and \eqref{ratio} give $C/(ST)>U^k/2$. By \eqref{round} and \eqref{shifted}, it follows that
\begin{equation}\label{Msize}
 M>U^{k-1}/4 .
\end{equation}

Write $\omega=v^k$ and $Q_0=Q/4=2mv-v^2-1$. Then $v$ is invertible modulo $Q_0$ and $v+v^{-1}\equiv2m$. We use the power congruence of J.~Robinson in the form recalled by Vsemirnov \cite[Lemma 9]{Vse}. The two sequences $v^j-v^{-j}$ and $(v-v^{-1})\psi_m(j)$ satisfy the same recurrence and agree for $j=0,1$ modulo $Q_0$. Multiplying the congruence at $j=k+1$ by $v^{k+1}$ gives
\begin{equation}
 Q_0\di R_0(\omega),\qquad R_0(t)=(v^2-1)St-v^2t^2+1 .
\end{equation}
Since $Q_0\di pR_0(u)$, elimination of the term in $S$ gives
\begin{equation}\label{exact}
 Q_0\di p(u-\omega)(v^2u\omega+1).
\end{equation}
The absolute value on the right is at most $2pW^2u\omega\max(u,\omega)$. To see that this is smaller than $Q_0>MW/2$, divide $U^{k-1}W/8$ by that upper bound. For $u\le\omega$ and $u\ge\omega$ respectively the quotient is bounded below by
\begin{equation}\label{twocases}
 \frac{L U^{k-2}}{16pW^{2k+1}},\qquad
 \frac{L^2 U^{k-3}}{16pW^{k+1}} .
\end{equation}
Both are greater than one by $U>2500W^3$ and $p=k+2\le9W^{k-7}$. In the first estimate at $k=7$ the powers of $W$ just balance. This proves $u=\omega$, and hence $Q\di R$.

\subsection{Removing the first-order term}
The classical binomial argument would now separate the positive powers of $U$ in $\mathcal Y(U)$. Formula \eqref{ratio} differs from $\mathcal Y(U)$ by an amount too large for this operation. We record the correction in a form that also applies to the converse.

\begin{lem}\label{estimate}
Retain \eqref{base} and suppose $k\ge7$ is odd, $u=v^k$, \eqref{indices} and \eqref{Msize} hold, and $z$ is given by \eqref{shifted}. In particular $W>2k$ and $U>2500W^3$ since $v>W/2$. Put
\begin{equation}\label{digits}
 m_*=\sum_{i=0}^{k-1}\binom Wi U^{k-1-i},\qquad \beta=\binom Wk .
\end{equation}
If $0<z<2u$ or $M=m_*+D$, then $M=m_*+D$ and $|z-\beta|\le21W$.
\end{lem}
\begin{proof}
Write $Y_0=\mathcal Y(U)$. We have $U^k\le Y_0\le U^k/(1-W/U)<2U^k$ by the binomial theorem. The ratio $\mathcal Y(t_0)/Y_0$ is
\begin{equation}
 \frac{(1+1/(M(U+1)))^W}{(1+1/(MU))^{W-k}},
\end{equation}
and differs from one by at most $2W/(MU)$, by the same geometric bound. Taylor's inequality for $(1+x)^{-k}$ at $x=0$ gives an error at most $k(k+1)/(2M^2)$ after the linear term. Thus
\begin{equation}\label{firstorder}
 \frac C{ST}=Y_0-kY_0/M+\xi,\qquad |\xi|\le18W .
\end{equation}
For clarity, the error is bounded by
$2U^k\big(2W/(MU)+2W/M^2+k(k+1)/(2M^2)\big)$.
The first term contributes at most $16W$ by \eqref{Msize}, and the others together less than $2W$ since $U>2500W^3$.

If $0<z<2u$, comparison with \eqref{shifted} gives
\begin{equation}
 (M-k)(Y_0/M-U)=z-DU+\theta-\xi .
\end{equation}
Hence $|Y_0/M-U|<1$, since $D\le U^2$ and $M>U^{k-1}/4$. For the other hypothesis expand
\begin{equation}\label{expansion}
 Y_0=m_*U+\beta+\rho,\qquad
 0\le\rho\le\frac{\beta W}{U-W}\le\frac{2W}{L}.
\end{equation}
Here successive terms after $\beta$ decrease by a ratio at most $W/U$, and $\beta\le u$ by pairing the factors around $v$. If $M=m_*+D$ the same bound $|Y_0/M-U|<1$ follows from \eqref{expansion} directly.

It follows from \eqref{firstorder} in either case that
\begin{equation}
 \left|z-(m_*+D-M)U-\beta\right|
 \le 18W+k+1+2W/L\le21W .
\end{equation}
Under the first hypothesis the integral coefficient of $U$ must vanish, since $U=Lu$, $\beta\le u$ and $u>W^2$. Under the second it is already zero.
\end{proof}

\subsection{Rounding in both directions}
The benefit of the centre $v$ is seen in the exact identity
\begin{equation}\label{paired}
 \frac{k!\,\beta}{u}=\prod_{i=1}^{(k-1)/2}(1-i^2/v^2),\qquad
 0\le 1-\frac{k!\,\beta}{u}\le\frac{k(k^2-1)}{24v^2}
 \le\frac{k^3}{6W^2}.
\end{equation}
The estimate follows by bounding the loss in a product of numbers in $[0,1]$ by the sum of their losses. Since $k!\,/u\le1/\beta$ and $\beta\ge\binom W3$, Lemma~\ref{estimate} gives, with $\eta=k!z/u$,
\begin{equation}\label{eta}
 \eta\le1+130/W^2,\qquad |1-\eta|\le 130/W^2+k^3/(6W^2).
\end{equation}
In the necessary direction \eqref{round} gives $k!=\eta u/z<2f$. In all three constructions $f\le 2pW/K$. Consequently
\begin{equation}\label{precision}
 f|1-\eta|\le\frac{8p^2(130+k^3/6)}{K^2 k!}<\frac1{100}.
\end{equation}
For the last inequality the bound at $k=7$ suffices, since the ratio of successive upper bounds is at most $(10/9)^2(8/7)^3/8<1$. Therefore
\begin{equation}
 |k!-f|\le |1-\eta|\,u/z+|u/z-f|<1 .
\end{equation}
This proves $f=k!$.

Conversely, take $f=k!$ and $M=m_*+D$. Inequality \eqref{Msize} is immediate, as is $U>2500W^3$ from $u=v^k$. The second hypothesis of Lemma~\ref{estimate} gives $z\ge\binom W3-21W>4W^2$, and \eqref{eta} gives
\begin{equation}\label{conversebound}
 |f-u/z|= f|1-\eta|/\eta<1/8 .
\end{equation}
Here \eqref{precision} applies directly since $f=k!$. These bounds give $d>X^2/2$ and $d_{10}>MX^2/2$, using $M\ge U^{k-1}$. They also imply $d_+>0$ and $d_->0$. Indeed the additional losses in $d_-/(MX)$ are $U^2/M$ and $U^4/(Mz)$, whose sum is less than $1/4$.

\section{Primality and existence of witnesses}\label{endproof}
The residue test is immediate at ten arguments, since $f\equiv1\pmod p$ by definition. For a composite $p\ge4$ its least prime divisor is at most $p-2$ and divides $(p-2)!$, precluding this residue. To complete the other two arguments we shall use the index of $C$ once more.

\subsection{The omitted divisor}
At eleven and twelve arguments, $M\di Z$, $Q\di R$ and $2C\di J_0-B$. Equation \eqref{ysign} can therefore be written as an equality of integers
\begin{equation}\label{lastdiv}
 p\left(y+\frac ZM+\frac RQ+\frac{J_0-B}{2C}\right)+f-1
 =\frac{\lambda}{2CMQ\nu^2}\big((2d_l-1)J_1^2-V+\Lambda\big).
\end{equation}
The prefactor on the right is a multiple of $C$ by \eqref{ratioLambda}.

Suppose that $p$ is composite and let $\ell$ be its least prime divisor. In the ring $\mathbb F_\ell[t]/(t^2-(A^2-1))$, the elements $x+yt$ with $x^2-(A^2-1)y^2=1$ form a group under multiplication. Conjugation supplies the inverse, even when the defining quadratic has a repeated root. There are at most $2\ell$ such elements, by fixing $y$. Since $p\ge9$ and $\ell\le\sqrt p$, we have $2\ell\le k$. The order of $A+t$ therefore divides $k!$. In particular,
\begin{equation}
 (A+t)^{Kk!}=1,\qquad \ell\di \psi_A(Kk!)=C .
\end{equation}
Equation \eqref{lastdiv} gives $\ell\di f-1$, whereas $\ell\di f$. This contradiction excludes every composite positive value.

\subsection{Constructing the long witnesses}
Let $p\ge11$ be prime, $k=p-2$ and $f=k!$. Pairing inverse residues modulo $p$ gives $(p-1)!\equiv-1\pmod p$, hence $p\di f-1$. At ten arguments $\tau=(f-1)/p$ is a positive odd integer, giving $f_0=(\tau-1)/2$. At eleven and twelve arguments $f_0=k!/2-k-1$ is even and nonnegative. Now take $B$ as in \eqref{base}, $u=v^k$, $U=Lu$, $M=m_*+D$ and $b_0=\nu M$. Use \eqref{indices} for $C,S,T$. All these choices precede the selection of $i_0,j,y$.

We have $u_0=u-(K+1)W\ge0$. At ten arguments $\tau\equiv-p\pmod4$ since $4\di f$, and $u_0\equiv-(k-1)/2\pmod2$ since $W$ is odd. Thus $f_0+u_0$ is even. The recurrence makes $S$ even and $T$ odd, so \eqref{ST} gives integral $S_0,T_0$ in every case. They are nonnegative by $S\ge m^k$, $T\ge n^{W-k}$, $b_0\le M(U+1)$ and $M\ge U^{k-1}$. At twelve arguments take
\begin{equation}
 h=\chi_n(W-k+1)-(D+k)UT-M^2-M .
\end{equation}
This is odd and $h/T\ge(M-D-k)U$ by \eqref{shifted}, so $h_0=(h-k)/2$ is a nonnegative integer. The converse in Sec.~\ref{factorial} gives $d_l>0$ and $d_->0$. We have $M\di Z$ by \eqref{basic}, $Q\di R$ by the power identity and $b\di c$ in all cases.

We next choose the first auxiliary power. In the following display let $E_1$ denote a prescribed positive factor and $q_1$ the square used with it.
\begin{equation}\label{mult}
 (E_1,q_1)=
 \begin{cases}
 (2C^2\bar Q,q)&l=12,\\
 (4C^2 Q,qr)&l=11,\\
 (4C^2,qr)&l=10 .
 \end{cases}
\end{equation}
By Lemma~\ref{bridge} take $Y$ a multiple of $pE_1\sqrt{q_1}$, and write $i=Y/(E_1\sqrt{q_1})$. Set $F=\chi_A(t)^2$ for the corresponding $t$. For $l=12$ put $F_0=F-1$, and for $l=11$ put $F_0=F-1-M\ge0$. We require $E=E_1 i$. At ten and twelve arguments take $i_0=i-1$. At eleven take
\begin{equation}
 i_0=i-1+(d_--1)(F-1)/C .
\end{equation}
This is nonnegative and integral since $C\di F-1$. Thus \eqref{F} holds, including the sign constraint that was incorporated in $E$.

The lemma supplies arbitrarily large $j$ with $2C\di J_0-B$, $J\di H+C$ and $I$ square. Hence $a\di e$ and $\Lambda$ can be taken integral with all signs positive. Also $\lambda/\bar a$ is a positive integer by \eqref{ratioLambda} and $p\di i$, or simply equals one at ten arguments. Solving \eqref{ysign} gives an integer $y$. It is eventually nonnegative. Indeed $\bar e$ is affine in $j$, and $V$ is affine except for $nTH^2$ at ten arguments. In this last case $2d_{10}-1>nT$ because $d_{10}>MX^2/2$ and $X>ST\ge T>n$. Thus the positive quadratic term dominates. We obtain $N=0$ and all the required equalities. Together with Remark~\ref{small} this proves Proposition~\ref{main}.

\section{Examples and exact checks}\label{checks}
The short witnesses make the interpretation of a positive image quite concrete. In the order of \eqref{inputs}, take all entries zero except those shown in Table~\ref{witness}. The value of $B$ in the last row is calculated separately for each arity.
\begin{table}[ht]
\centering
\begin{tabular}{c|rrrr}
$p$&2&3&5&7\\ \hline
$k$&0&1&3&5\\
$f_0$&1&0&0&0\\
$S_0$&0&2&1&0\\
$T_0$ for $l=12$&0&0&0&0\\
$T_0$ for $l=10,11$&0&$(B-2)/2$&$(B-4)/2$&$(B-6)/2$
\end{tabular}\par\smallskip
\caption{\emph{Complete witnesses from the fibre $b_0=0$.}}\label{witness}
\end{table}

The supplementary Python program evaluates the three formulas with exact integers. Its degree check uses the line on which $b_0=2t$ and every other input equals $t$. Taking $b_0=k$ would remove the highest part of $X$ in the shorter constructions. The differences of orders $36,69,277$ on the indicated line are nonzero and constant over the tested intervals. These tests give lower bounds. The upper bounds and the leading terms follow from Sec.~\ref{formula}.

For each odd candidate from $9$ to $41$ the program tests Wilson's residue and checks the corresponding modular identities by reducing Pell coordinates. At ten arguments it omits the Pell calculations if the prescribed $\tau$ is already impossible. It also checks the denominator calculation on $5487$ rational inputs and illustrates both reflection moduli. For $k=9,11,15$ at each arity it encloses $z$ in a rational interval. It sums through the constant term at $t_0$ in \eqref{ratio} and bounds the rest by $\binom Wk W/(t_0-W)$. The endpoints give positive inequality tests and the strict bound \eqref{conversebound}. The test of each quadratic is valid throughout the interval by concavity after division by $(ST)^2$. These checks do not build a complete long witness.

The accompanying Lean file separately verifies nine implications used in the argument. The first six concern the short linear equation in \eqref{coin}, the signed reduction to equality in \eqref{fold}, the linear two-index step at twelve arguments given the size bounds, the last step of \eqref{exact}, a single unweighted penalty under divisibility and size hypotheses, and the final contradiction from a common divisor in \eqref{lastdiv}. The formal linear two-index proof includes induction on the recurrence. The remaining three implications concern the reduced denominator after clearing the conic equation, restoration of divisibility by the full modulus from a bounded signed residue, and the sum of squares for the two smaller indices after reduction. The estimates, the construction of the long witnesses and Proposition~\ref{main} as a whole have not been formalized.

\section{Conclusions and Future Developments}
In this work we have obtained three degree bounds for the same positive image. The common feature is that a congruence between two points on Pell conics establishes that a third, initially unrestricted integer is itself a Pell coordinate. There is a second role for the recovered index. Its divisibility by a factorial makes the final coordinate vanish modulo a small prime divisor of a composite candidate. This allows one to omit a factor from the two longer formulas.

The behaviour of the degrees also indicates where the costs are incurred. At twelve arguments the two residuals of degree eighteen contribute on an equal footing. At eleven arguments one of the strict inequalities is carried by a free multiple in a Pell equation. At ten arguments the most expensive term is the product of the retained divisibility condition with the square of a large root. Reducing the modulus and then recovering it exactly makes a cubic approximation useful in this last case. It would be interesting to determine whether the same argument applies to two successive losses of modulus, or whether the approximation can be shortened by another choice of the base.

Finally, the degree is independent of the height of the witnesses. The freedom to choose a multiple of a period, used twice in the converse, can make even one input very large. An effective comparison of heights would require a separate analysis. These representations remain unsuitable for enumerating primes in practice.

\section*{Data availability}
The supplementary program \texttt{script\_primes\_v4.py}, its README, the output and the run manifest document the numerical checks in Sec.~\ref{checks}. They use no external data. The file \texttt{PrimeImages\_v2.lean} uses only the standard library of Lean 4.19.0.

\section*{Use of Generative AI}
OpenAI Codex assisted with the mathematical search, the development and checking of proofs, the literature search, the implementation of the exact computations and the preparation of the manuscript. The role and limits of the formal checks are specified in Sec.~\ref{checks}.

\end{document}